\documentclass[12pt]{article}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{pythonhighlight}
\usepackage{ytableau}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={The span of Procesi's proposed basis need not be invariant},
  pdfauthor={GPT-5.6 Sol and GPT-6 Astra, prompted by Darij Grinberg}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\newcommand{\kk}{\mathbf{k}}
\newcommand{\PP}{\mathcal{P}}
\newcommand{\JJ}{\mathcal{J}}
\newcommand{\SYT}{\operatorname{SYT}}
\newcommand{\cc}{\operatorname{cc}}
\newcommand{\Row}{\operatorname{Row}}
\newcommand{\Col}{\operatorname{Col}}
\newcommand{\Alt}{\operatorname{Alt}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Span}{\operatorname{span}}
\newenvironment{fineprint}{\medskip \begin{small}}{\end{small} \medskip}

\title{On a non-basis of the coinvariant algebra}
\author{GPT-5.6 Sol and GPT-6 Astra,\\prompted by Darij Grinberg}
\date{19 August 2026; rewritten 28 September 2026}

\begin{document}
\maketitle

\begin{abstract}
A conjecture arising from a question of Procesi proposes a basis of the
coinvariant algebra of $S_n$ consisting of column-antisymmetrized monomials
indexed by pairs of standard Young tableaux. We show that the proposed
family need not even span an $S_n$-subrepresentation: for $n=8$, a generator
of degree $15$ is sent outside the span by the adjacent transposition
$(4,5)$. The proof is an exact finite computation with an explicit
separating functional, requiring neither a rank computation nor
Gr\"obner reduction. We also retain an explicit relation for $n=7$,
where the basis assertion first fails, although the span is still invariant.
\end{abstract}

\section{The proposed family and the main result}
\label{sec.family}

Let $n\geq1$, let $\kk$ be a field of characteristic $0$, and define
\begin{align*}
 \text{the polynomial ring } \PP_n &=\kk[x_1,\ldots,x_n],\\
 \text{the ideal }\JJ_n&=(e_1,\ldots,e_n), \quad \text{and}\\
 \text{the quotient algebra }R_n&=\PP_n/\JJ_n,
\end{align*}
where $e_i$ is the $i$-th elementary symmetric polynomial. The symmetric
group $S_n$ acts by $\sigma(x_i)=x_{\sigma(i)}$ on $\PP_n$,
and this action descends to
the coinvariant algebra $R_n$. A bar denotes the image of a polynomial
in $R_n$.

We use English notation for Young tableaux: rows get shorter from top to bottom,
and standard tableaux increase along rows and down columns.
For a partition $\lambda\vdash n$, let $\SYT(\lambda)$ be the set of
standard tableaux of shape $\lambda$, and let $Y(\lambda)$ be its Young
diagram. A \emph{descent} of $S\in\SYT(\lambda)$ is an
$i\in\{1,\ldots,n-1\}$ such that $i+1$ lies in a lower row than $i$.
The \emph{cocharge tableau} $\cc(S)$ replaces each entry $i$ of $S$ by the
number of descents smaller than $i$. Write $d(S)$ for the sum of the entries
of $\cc(S)$.

\begin{example}
For instance,%
\[
\text{if }S=\ytableaushort{1257,348,6}\ \ \text{, then }
\cc(S)  =\ytableaushort{0012,113,2}
\]
(and the descents of $S$ are $2,5,7$).
\end{example}


For $S,T\in\SYT(\lambda)$, set
\[
 \mathbf{x}_T^S=\prod_{c\in Y(\lambda)}x_{T(c)}^{\cc(S)(c)}.
\]
Let $\Col T$ be the subgroup of $S_n$ consisting of all permutations
that preserve each column of $T$ as a set. Define
\[
 \nabla_{\Col T}^{-}=\sum_{\sigma\in\Col T}\sgn(\sigma)\,\sigma
 \in \kk[S_n],
 \qquad
 F_T^S=\nabla_{\Col T}^{-}\mathbf{x}_T^S.
\]
These polynomials $F_T^S$ are homogeneous of degree $d(S)$. For example, when $S$
is the tableau filled consecutively along its rows, $\cc(S)$ is constant
with value $i-1$ in row $i$, and the $F_T^S$ are the usual
Specht--Vandermonde polynomials.

Allen records the conjecture that
\begin{equation}\label{eq.family}
 \left(\overline{F_T^S}\right)_{\lambda\vdash n,\ S,T\in\SYT(\lambda)}
\end{equation}
is a basis of $R_n$ \cite[(I.5)]{Allen93}. He attributes the basis problem
and a proposed construction to Procesi, while describing the basis assertion
as an informally circulated conjecture \cite{Allen92}.
Two closely related constructions do give bases: row symmetrization alone
\cite[Theorem I.1]{Allen93}, and row symmetrization followed by column
antisymmetrization \cite[Theorem 1(1)]{ArTeYa97}. In our notation these are,
respectively,
\[
 \left(\overline{\nabla_{\Row T}\mathbf{x}_T^S}\right)_{\lambda,S,T}
 \quad\text{and}\quad
 \left(\overline{\nabla_{\Col T}^{-}\nabla_{\Row T}\mathbf{x}_T^S}
 \right)_{\lambda,S,T},
\]
where $\nabla_{\Row T}$ is the sum of the permutations preserving each
row of $T$ as a set, and the indexing sets are as in \eqref{eq.family}.

The failure of \eqref{eq.family} is stronger than linear dependence.
For any $d\geq 0$, set
\[
 W_{n,d}=\Span_{\kk}\left\{\overline{F_T^S}:
 \lambda\vdash n,\ S,T\in\SYT(\lambda),\ d(S)=d\right\}
 \subseteq (R_n)_d.
\]
The span of the whole family \eqref{eq.family} is the graded space
$W_n=\bigoplus_{d\geq0}W_{n,d}$.

\begin{theorem}\label{thm.noninvariance}
The space $W_{8,15}$ is not $S_8$-stable. More explicitly, take
\[
 S=\ytableaushort{1347,258,6},
 \qquad
 T=\ytableaushort{1245,367,8},
 \qquad
 \tau=(4,5).
\]
Then $d(S)=15$ and
\[
 \overline{F_T^S}\in W_{8,15},
 \qquad
 \tau\overline{F_T^S}\notin W_{8,15}.
\]
Consequently, the span $W_8$ of the entire proposed family is not an
$S_8$-subrepresentation of $R_8$.
\end{theorem}

If the definition of $F_T^S$ is extended to arbitrary bijective fillings $T$, then
$\sigma F_T^S=F_{\sigma T}^S$. But $\sigma T$ need not be standard.
The theorem shows that restricting to standard $T$ can destroy invariance,
even after passing to the coinvariant algebra.

\section{An explicit certificate of non-invariance}
\label{sec.certificate}

We prove Theorem~\ref{thm.noninvariance} by constructing a linear functional
on $(R_8)_{15}$ that vanishes on $W_{8,15}$ but not on
$\tau\overline{F_T^S}$. All the identities needed to check this certificate
are identities over the integers.

\subsection*{The alternating pairing}
For general $n$, put
\[
 N=\binom{n}{2},\qquad
 \Delta=\prod_{1\leq i<j\leq n}(x_j-x_i),\qquad
 \Alt(h)=\sum_{\sigma\in S_n}\sgn(\sigma)\,\sigma(h)
\]
for any polynomial $f \in \PP_n$.
Every alternating polynomial is divisible by $\Delta$. In particular, an
alternating polynomial of degree less than $N$ is zero.

\begin{lemma}\label{lem.functional}
Let $0\leq d\leq N$, and let $g\in\PP_n$ be homogeneous of degree $N-d$.
For every homogeneous $f$ of degree $d$, there is a unique scalar
$L_g(f) \in \kk$ such that
\begin{equation}\label{eq.pairing}
 \Alt(fg)=L_g(f)\Delta.
\end{equation}
The linear functional $L_g$ vanishes on $(\JJ_n)_d$, and therefore defines
a linear functional on $(R_n)_d$.
\end{lemma}

\begin{proof}
The existence and uniqueness follow from divisibility by $\Delta$ and
$\deg(fg)=N$.
Now, recall that the map $\Alt : \PP_n \to \PP_n$ is $\PP_n^{S_n}$-linear,
where $\PP_n^{S_n} \subseteq \PP_n$ is the subalgebra consisting of the
symmetric polynomials.
In particular, $\Alt(e_i p) = e_i \Alt(p)$ for any $i \geq 1$ and
any $p \in \PP_n$.
Thus, if $f=e_i h$ is homogeneous of degree $d$, then
\[
 \Alt(fg)=e_i\Alt(hg)=0,
\]
since $\deg(hg)=N-i<N$ (and $\Alt$ annihilates anything of degree
$<N$). But products of this form $e_i h$ span $(\JJ_n)_d$.
Thus, $L_g$ vanishes on $(\JJ_n)_d$, as desired.
\end{proof}

Here is a coefficient formula for this functional. For
$v\in\mathbb Z_{\geq0}^{n}$, define $\varepsilon(v)$ to be the sign of the
permutation $v$ of $(0,1,\ldots,n-1)$ if $v$ is such a permutation, and to
be $0$ otherwise. If $g=\sum_b g_bx^b \in (\PP_n)_{N-d}$, then
\begin{equation}\label{eq.coefficient}
 L_g(x^a)=\sum_b g_b\,\varepsilon(a+b)
 \qquad\text{for all }a\in\mathbb Z_{\geq0}^{n}\text{ with }\sum_i a_i=d.
\end{equation}
Indeed, this follows from the equality
\[
 \Alt(x^c) = \varepsilon(c) \Delta \qquad \text{ for all } c\in \mathbb Z_{\geq 0}^n
 \text{ satisfying } \sum_i c_i \leq N,
\]
which is very easy to prove:
A degree-$N$ monomial is sent to $0$ by $\Alt$ unless its exponents
are distinct. The only $n$ distinct nonnegative integers summing to $N$
are $0,1,\ldots,n-1$, and any monomial $x^c$ whose exponents are
$0,1,\ldots,n-1$ is sent by $\Alt$ to
$\varepsilon(c)\Delta$.

\subsection*{The separating polynomial}
Now take $n=8$ and $d=15$, so that $N-d=13$.
For $I=\{i_1<\cdots<i_m\}$ and nonnegative integers $a_1,\ldots,a_m$, write
\[
 D_I(a_1,\ldots,a_m)
 =\det\left(x_{i_r}^{a_s}\right)_{1\leq r,s\leq m}.
\]
Set
\[
 A=\{1,5,6\},\qquad B=\{2,7,8\},\qquad C=\{3,4\}.
\]
\begin{samepage}
Our certificate is the degree-$13$ polynomial
\begin{equation}\label{eq.separator}
 g=D_A(0,1,2)\,q \in (\PP_n)_{N-d},
\end{equation}
where
\begin{align*}
 q={}&D_B(0,1,2)\bigl(103D_C(0,7)+48D_C(1,6)\bigr)\\
 &-32D_B(0,2,3)D_C(2,3)
   +105D_B(1,2,3)D_C(1,3)\\
 &+\bigl(-32D_B(0,1,6)+77D_B(1,2,4)\bigr)D_C(1,2)\\
 &-60D_B(0,1,7)D_C(0,2)
   +77D_B(0,2,7)D_C(0,1).
\end{align*}
\end{samepage}
Thus $g$ is specified by eight products of determinants of sizes at most
$3\times3$.

\subsection*{Verification and conclusion}
For the tableaux in Theorem~\ref{thm.noninvariance},
\[
 \cc(S)=\ytableaushort{0113,124,3},
 \qquad
 \mathbf{x}_T^S=x_2x_3x_4x_5^3x_6^2x_7^4x_8^3.
\]
In particular, $d(S)=15$. With $g$ as in \eqref{eq.separator}, we now
claim that
\begin{align}
 L_g(F_{T'}^{S'})&=0
 &&\text{for all }\lambda\vdash8,\quad
 S',T'\in\SYT(\lambda),\quad d(S')=15,
 \label{eq.annihilation}\\
 L_g\bigl((4,5)F_T^S\bigr)&=-1440.
 \label{eq.separation}
\end{align}

There are $3736$ indexed pairs in \eqref{eq.annihilation}. The standalone
script supplied with this note \cite{verify} verifies every one of these
identities using \eqref{eq.coefficient}: it expands the small determinants
in $g$, generates standard tableaux recursively by removing the largest
entry at a corner, and sums the signed monomials in each $F_{T'}^{S'}$.
All operations are exact integer operations. In particular, this
verification uses no rank computation, modular inference, or Gr\"obner
basis. Formula~\eqref{eq.coefficient} also makes the check reproducible
without the supplied implementation.

By Lemma~\ref{lem.functional}, $L_g$ descends to $(R_8)_{15}$.
Equation~\eqref{eq.annihilation} says that it annihilates $W_{8,15}$,
whereas \eqref{eq.separation} shows that it does not annihilate
$(4,5)\overline{F_T^S}$. Since $-1440\neq0$ in every characteristic-$0$
field, this proves Theorem~\ref{thm.noninvariance} over every such field.

\begin{remark}[Small cases]\label{rem.small}
The supplementary checks \cite{verify} show that \eqref{eq.family} is a
basis for $n\leq6$. For $n=7$, its only failure is in degree $10$, where
$W_{7,10}$ has codimension $21$ but is nevertheless $S_7$-stable.
Also, $W_{8,10}$ is $S_8$-stable. Thus invariance can persist even when the basis assertion fails,
but it is not a general property of the construction.
None of these supplementary checks is needed for
Theorem~\ref{thm.noninvariance}.
\end{remark}

\clearpage
\appendix
\section{An explicit relation for seven variables}
\label{sec.relation}

For $n=7$, the following relation is already sufficient to show
that the family \eqref{eq.family} is not a basis of $R_n$.
Let
\[
 \mathcal A=\left\{U\in\SYT(3,2,1):
 \text{the entry $3$ occupies cell $(1,2)$ or $(2,1)$ in $U$}\right\}.
\]
This set has $12$ elements. For
$\mu\in\{(3,3,1),(3,2,2),(3,2,1,1)\}$, let $U^\mu$ be the tableau
obtained from $U$ by
adjoining the unique cell of $\mu/(3,2,1)$ and filling it with $7$.
Define
\[
 E_\mu(S)=\sum_{U\in\mathcal A}\overline{F_{U^\mu}^{S}}
 \qquad\text{for all }S\in\SYT(\mu).
\]
Writing tableaux by their rows, separated by vertical bars, we have in $R_7$:
\begin{align*}
 0={}
 &5E_{(3,2,1,1)}[134\mid26\mid5\mid7]
      +3E_{(3,2,1,1)}[127\mid34\mid5\mid6]\\
 &+9E_{(3,2,1,1)}[124\mid37\mid5\mid6]
      -2E_{(3,2,1,1)}[126\mid35\mid4\mid7]\\
 &-4E_{(3,3,1)}[134\mid256\mid7]
      +16E_{(3,3,1)}[126\mid357\mid4]\\
 &+24E_{(3,3,1)}[124\mid357\mid6]
      -12E_{(3,2,2)}[134\mid26\mid57]\\
 &-24E_{(3,2,2)}[124\mid35\mid67]
      -8E_{(3,2,2)}[126\mid35\mid47].
\end{align*}
All $120$ summands have degree $10$ and distinct indices $(S,T)$, so the
relation is nontrivial. The raw sum reduces to zero over $\mathbb Z$ using
the Gr\"obner basis
\[
 h_i(x_i,x_{i+1},\ldots,x_7)
 \qquad\text{for all }1\leq i\leq7
\]
of $\JJ_7$ for lexicographic order $x_1>\cdots>x_7$, whose leading monomials
are $x_i^i$. The supplementary script \cite{verify} checks this reduction.
The first-failure and stability assertions in Remark~\ref{rem.small}
require separate checks; they do not follow from this one relation.

\paragraph{Manifest.}
Written by GPT-5.6 Sol and subsequently revised and extended by GPT-6
Astra, at Darij Grinberg's prompting. DG has verified all claims and proofs
using his own SageMath code (see Subsection~\ref{subsec.dg-verify})
written independently of GPT's .py files.

\section{Ancillary files}
\label{sec.anc}

\subsection{\texttt{README.txt}}

\begin{python}
THE SPAN OF PROCESI'S PROPOSED BASIS NEED NOT BE INVARIANT
Rewritten 28 September 2026
=======================================================

MANUSCRIPT
----------
procesi-noninvariant-span.tex
procesi-noninvariant-span.pdf

The rewritten note centers on non-invariance of W_{8,15}. It gives the
witness tableaux, the transposition (4,5), the full separating polynomial
as eight products of small determinants, and the alternating-pairing
argument that turns the exact calculation into a proof.

Small-case stability is confined to Remark 2.2. The seven-variable
relation is retained in Appendix A. The block-repair and polynomial-orbit
discussions have been removed from the manuscript.

The TeX file is self-contained; no separate bibliography file is needed.
Compile twice with a standard TeX installation:

  pdflatex procesi-noninvariant-span.tex
  pdflatex procesi-noninvariant-span.tex

The source uses amsmath, amssymb, amsthm, microtype, ytableau, geometry,
hyperref, and T1 font encoding. The compiled PDF has five pages at 12pt.
The earlier manuscript has not been overwritten.

MAIN RESULT: INDEPENDENT, STANDALONE CHECK
----------------------------------------
Files:
  procesi-n8-nonstability-verification.py
  procesi-n8-nonstability-results.txt

Requirements: Python 3.10 or later and NumPy. From this directory, run:

  python procesi-n8-nonstability-verification.py

This script has no dependency on either of the other verification scripts.
Its recipe for g is written directly in the determinant notation of the
rewritten manuscript. It gives exactly the same integer polynomial as the
Schur-function presentation in the preceding version of the certificate.

The script checks that the witness tableaux are standard, the witness
has degree 15, the separator has degree 13, all 3736 indexed generators
are annihilated, and the permuted witness has functional value -1440.

No floating-point arithmetic, modular rank, Groebner reduction, or large
nullspace calculation is used. Fixed-width integer accumulation has an
explicit checked bound; remaining sums use arbitrary-precision integers.
This check proves the main theorem independently of all small-case data.
The exact dimension of W_{8,15} is not needed and is not asserted.

OPTIONAL: SEVEN-VARIABLE RELATION AND SMALL CASES
------------------------------------------------
Files:
  procesi-conjecture-19-1-verification.py
  procesi-conjecture-19-1-verification-results.txt

Requirements: Python 3.10 or later, NumPy, and SymPy. Run:

  python procesi-conjecture-19-1-verification.py --all-degrees

Do not run this script with Python's -O option: it uses assertions.
This is the earlier, unchanged audit. It checks the explicit n=7
relation over the integers, the exact degree-10 deficiency, stability,
and full rank in all other degrees for n<=7. It also retains older
block-repair and polynomial-orbit checks that are not discussed or
needed in the rewritten manuscript.

OPTIONAL: DEGREE 10 FOR EIGHT VARIABLES
--------------------------------------
Files:
  procesi-n8-degree10-stability-verification.py
  procesi-n8-degree10-stability-results.txt

Requirements: Python 3.10 or later, NumPy, and SymPy. Keep all three
.py files in the same directory, and run:

  python procesi-n8-degree10-stability-verification.py

This proves that W_{8,10} is stable, using complete orbits of annihilating
covectors, exact annihilation identities, and complementary modular lower
bounds. It does not infer a characteristic-zero upper bound from a small
modular rank. This is only the optional small-case observation in Remark
2.2 and is not part of the proof of non-invariance in degree 15.

REPRODUCIBILITY AND SCOPE
-------------------------
All three .txt results files were regenerated successfully for this
rewrite. The main result is an explicit counterexample at n=8, d=15;
there is no assertion here that non-invariance holds for every n>=8 or
in every degree. The five-page note contains all formulas needed to
reproduce the main certificate without using the supplied implementation.
\end{python}

\subsection{\texttt{procesi-n8-nonstability-verification.py}}

\begin{fineprint}
\begin{python}
#!/usr/bin/env python3
"""Exact counterexample to stability of the column-only span, n=8, degree=15.

Run with Python 3.10+ and NumPy:
    python procesi-n8-nonstability-verification.py

This is a standalone certificate. It does not use floating-point arithmetic,
modular ranks, a Groebner basis, or a large nullspace computation.

For I={i_1<...<i_m}, put D_I(a_1,...,a_m)=det(x_{i_r}^{a_s}).
Let A={1,5,6}, B={2,7,8}, C={3,4}. The separating polynomial is
  g = D_A(0,1,2) * q,
where q is the following sum of eight products of small determinants:

  103 D_B(0,1,2) D_C(0,7) + 48 D_B(0,1,2) D_C(1,6)
  -32 D_B(0,2,3) D_C(2,3) +105 D_B(1,2,3) D_C(1,3)
  -32 D_B(0,1,6) D_C(1,2) + 77 D_B(1,2,4) D_C(1,2)
  -60 D_B(0,1,7) D_C(0,2) + 77 D_B(0,2,7) D_C(0,1).

The determinant recipe matches the separating polynomial in the rewritten note,
"The span of Procesi's proposed basis need not be invariant."

Let Alt(f)=sum_{sigma in S_8} sign(sigma)*sigma(f) and
Delta=product_{1<=i<j<=8}(x_j-x_i). For homogeneous f of degree 15, define
L(f) by Alt(f*g)=L(f)*Delta. Since deg(g)=13 and deg(Delta)=28, L
annihilates the degree-15 part of the symmetric ideal: if f=e_i*h,
then Alt(f*g)=e_i*Alt(h*g)=0 because deg(h*g)=28-i<28.

For a monomial x^a, L(x^a)=sum_b g_b*epsilon(a+b), where epsilon(v)
is the sign of the permutation v when v permutes 0,...,7, and is zero
otherwise. The NumPy table below computes these INTEGERS exactly.

The program checks all 3736 indexed column-only polynomials of degree 15,
and then checks a specific generator F with L((4,5)F)=-1440 != 0.
Thus W_{8,15} is not S_8-stable, over every characteristic-zero field.

Rows of tableaux are listed from top to bottom, and permutations act by
x_i -> x_{sigma(i)}, as in procesi-noninvariant-span.tex.
"""
from __future__ import annotations

from functools import lru_cache
from itertools import permutations, product
from time import perf_counter
from typing import Iterator

try:
    import numpy as np
except ImportError as exc:
    raise SystemExit('This certificate requires NumPy.') from exc

N = 8
Exponent = tuple[int, ...]
Tableau = tuple[tuple[int, ...], ...]
Polynomial = dict[Exponent, int]

# (integer coefficient, increasing exponents on B, increasing exponents on C).
RECIPE = (
    (103, (0, 1, 2), (0, 7)),
    (48,  (0, 1, 2), (1, 6)),
    (-32, (0, 2, 3), (2, 3)),
    (105, (1, 2, 3), (1, 3)),
    (-32, (0, 1, 6), (1, 2)),
    (77,  (1, 2, 4), (1, 2)),
    (-60, (0, 1, 7), (0, 2)),
    (77,  (0, 2, 7), (0, 1)),
)
BLOCKS = ((0, 4, 5), (1, 6, 7), (2, 3))  # zero-based A, B, C
S: Tableau = ((1, 3, 4, 7), (2, 5, 8), (6,))
T: Tableau = ((1, 2, 4, 5), (3, 6, 7), (8,))

def require(condition: bool, message: str) -> None:
    if not condition:
        raise RuntimeError(message)

def sign(p: tuple[int, ...]) -> int:
    return -1 if sum(p[i] > p[j] for i in range(len(p))
                     for j in range(i + 1, len(p))) 

@lru_cache(None)
def signed_permutations(m: int) -> tuple[tuple[tuple[int, ...], int], ...]:
    return tuple((p, sign(p)) for p in permutations(range(m)))

def partitions(n: int, maximum: int | None = None) -> Iterator[tuple[int, ...]]:
    if n == 0:
        yield ()
        return
    if maximum is None:
        maximum = n
    for m in range(min(maximum, n), 0, -1):
        for tail in partitions(n - m, m):
            yield (m,) + tail

@lru_cache(None)
def tableaux(shape: tuple[int, ...]) -> tuple[Tableau, ...]:
    if not shape:
        return ((),)
    n = sum(shape)
    result = []
    for r, length in enumerate(shape):
        if r + 1 < len(shape) and length == shape[r + 1]:
            continue
        smaller = list(shape)
        smaller[r] -= 1
        if smaller[-1] == 0:
            smaller.pop()
        for t in tableaux(tuple(smaller)):
            rows = list(t)
            if r == len(rows):
                rows.append((n,))
            else:
                rows[r] = rows[r] + (n,)
            result.append(tuple(rows))
    return tuple(result)

@lru_cache(None)
def cocharge(t: Tableau) -> Tableau:
    n = sum(map(len, t))
    row = [0] * (n + 1)
    for r, entries in enumerate(t):
        for x in entries:
            row[x] = r
    labels = [0] * (n + 1)
    for i in range(2, n + 1):
        labels[i] = labels[i - 1] + int(row[i] > row[i - 1])
    return tuple(tuple(labels[x] for x in entries) for entries in t)

def degree(t: Tableau) -> int:
    return sum(map(sum, cocharge(t)))

def column_polynomial(s: Tableau, t: Tableau) -> Polynomial:
    exp = [0] * N
    for labels, entries in zip(cocharge(s), t):
        for c, x in zip(labels, entries):
            exp[x - 1] = c
    f = {tuple(exp): 1}
    for j in range(len(t[0])):
        block = tuple(row[j] - 1 for row in t if len(row) > j)
        out: Polynomial = {}
        for exp, coeff in f.items():
            for p, parity in signed_permutations(len(block)):
                permuted = list(exp)
                for i, k in enumerate(p):
                    permuted[block[k]] = exp[block[i]]
                key = tuple(permuted)
                out[key] = out.get(key, 0) + parity * coeff
        f = {exp: c for exp, c in out.items() if c}
    return f

def separating_polynomial() -> Polynomial:
    g: Polynomial = {}
    for scalar, b_powers, c_powers in RECIPE:
        local = []
        for block, powers in zip(BLOCKS, ((0, 1, 2), b_powers, c_powers)):
            m = len(block)
            require(len(powers) == m, 'Determinant has the wrong size.')
            # Expand det(x_i^{powers_j}) by its signed permutations.
            local.append(tuple((tuple(powers[j] for j in p), parity)
                               for p, parity in signed_permutations(m)))
        for terms in product(*local):
            exp = [0] * N
            coeff = scalar
            for block, (powers, parity) in zip(BLOCKS, terms):
                coeff *= parity
                for i, power in zip(block, powers):
                    exp[i] = power
            key = tuple(exp)
            g[key] = g.get(key, 0) + coeff
    return {exp: c for exp, c in g.items() if c}

def functional_table(g: Polynomial) -> tuple[np.ndarray, np.ndarray]:
    """Return L(x^a), indexed by the base-8 encoding of a in {0,...,7}^8."""
    perms = np.array(list(permutations(range(N))), dtype=np.int64)
    signs = np.array([sign(tuple(map(int, p))) for p in perms], dtype=np.int64)
    weights = np.array([N ** i for i in range(N)], dtype=np.int64)
    values = np.zeros(N ** N, dtype=np.int64)
    # For any fixed a, at most one contribution from each monomial of g
    # reaches this table entry. This bounds every intermediate partial sum.
    bound = sum(abs(c) for c in g.values())
    require(bound < 2 ** 63, 'Integer accumulator bound exceeds int64.')
    for exp, coeff in g.items():
        b = np.array(exp, dtype=np.int64)
        valid = np.all(perms >= b, axis=1)
        differences = perms[valid] - b
        indices = differences @ weights
        np.add.at(values, indices, coeff * signs[valid])
    require(int(np.max(np.abs(values))) <= bound, 'Accumulator bound violated.')
    return values, weights

def evaluate(f: Polynomial, values: np.ndarray, weights: np.ndarray) -> int:
    answer = 0  # Python integer: arbitrary precision.
    for exp, coeff in f.items():
        if any(e >= N or e < 0 for e in exp):
            continue
        index = sum(e * int(w) for e, w in zip(exp, weights))
        answer += coeff * int(values[index])
    return answer

def main() -> None:
    start = perf_counter()
    shape = tuple(map(len, S))
    require(S in tableaux(shape) and T in tableaux(shape), 'Witness tableaux are not standard.')
    require(degree(S) == 15, 'Witness has the wrong cocharge degree.')
    g = separating_polynomial()
    require(all(sum(exp) == 13 for exp in g), 'Separator has the wrong degree.')
    print(f'Separating polynomial: {len(g)} integer monomials, degree 13.')
    values, weights = functional_table(g)
    print('Alternating top-coefficient functional constructed with exact integers.')
    count = 0
    for shape in partitions(N):
        ts = tableaux(shape)
        for s in ts:
            if degree(s) != 15:
                continue
            for t in ts:
                result = evaluate(column_polynomial(s, t), values, weights)
                require(result == 0, f'Annihilation failed for S={s}, T={t}: {result}.')
                count += 1
    require(count == 3736, f'Unexpected number of family members: {count}.')
    print(f'All {count} indexed degree-15 column-only polynomials are annihilated.')
    f = column_polynomial(S, T)
    acted = {}
    for exp, coeff in f.items():
        e = list(exp)
        e[3], e[4] = e[4], e[3]
        acted[tuple(e)] = coeff
    before = evaluate(f, values, weights)
    after = evaluate(acted, values, weights)
    require(before == 0, 'Original witness is not annihilated.')
    require(after == -1440, f'Unexpected permuted-witness value: {after}.')
    print('S = [1347 | 258 | 6]')
    print('T = [1245 | 367 | 8]')
    print('cc(S) = [0113 | 124 | 3]')
    print(f'L(F_T^S) = {before}')
    print(f'L((4,5) F_T^S) = {after}')
    print('CONCLUSION: W_{8,15} is not S_8-stable in characteristic zero.')
    print(f'All checks passed in {perf_counter() - start:.2f} seconds.')

if __name__ == '__main__':
    main()
\end{python}
\end{fineprint}

\subsection{\texttt{procesi-n8-nonstability-results.txt}}

\begin{fineprint}
\begin{python}
Separating polynomial: 576 integer monomials, degree 13.
Alternating top-coefficient functional constructed with exact integers.
All 3736 indexed degree-15 column-only polynomials are annihilated.
S = [1347 | 258 | 6]
T = [1245 | 367 | 8]
cc(S) = [0113 | 124 | 3]
L(F_T^S) = 0
L((4,5) F_T^S) = -1440
CONCLUSION: W_{8,15} is not S_8-stable in characteristic zero.
All checks passed in 1.84 seconds.
\end{python}
\end{fineprint}

\subsection{\texttt{procesi-n8-degree10-stability-verification.py}}

\begin{fineprint}
\begin{python}
#!/usr/bin/env python3
"""Exact verification that W_{8,10} IS stable, despite failure in degree 15.

Requirements: Python 3.10+, NumPy, SymPy. Keep these three scripts together:
    procesi-conjecture-19-1-verification.py
    procesi-n8-nonstability-verification.py
    procesi-n8-degree10-stability-verification.py
Run this script directly. No C/C++ compiler is required.

For k=2,3, respectively, use the degree-18 polynomials
 Delta_{1,...,6} Delta_{7,8} s_(1,1)(x7,x8),
 Delta_{1,...,5} Delta_{6,7,8} s_(2,2,1)(x6,x7,x8).
Their alternating top-coefficient functionals descend to R_{8,10}.
Each orbit, up to signs, is indexed by k-element subsets of {1,...,8}.
The script checks that all these covectors annihilate the proposed family.
Their combined rank is 48 modulo 1000003. The family rank is 2445 modulo
that prime, and 2445+48=2493=dim R_{8,10}. Hence both ranks are EXACT over Q,
and these orbit covectors form the entire annihilator of W_{8,10}.
That annihilator is stable, being a span of complete group orbits; therefore
W_{8,10} is stable as well. Extension of scalars covers characteristic zero.
"""
from __future__ import annotations
import importlib.util
from pathlib import Path
from itertools import combinations
from time import perf_counter
import numpy as np

ROOT = Path(__file__).resolve().parent

def load(name: str, filename: str):
    path = ROOT / filename
    if not path.is_file():
        raise SystemExit(f'Missing companion file: {filename}')
    spec = importlib.util.spec_from_file_location(name, path)
    module = importlib.util.module_from_spec(spec)
    spec.loader.exec_module(module)
    return module

audit = load('original_audit', 'procesi-conjecture-19-1-verification.py')
sep = load('alternating_pairing', 'procesi-n8-nonstability-verification.py')

def canonical_separator(k: int, lam: tuple[int, ...]):
    m = 8 - k
    padded = lam + (0,) * (k - len(lam))
    e = tuple(j + padded[k - 1 - j] for j in range(k))
    return {tuple(p) + tuple(e[j] for j in q): s * t
            for p, s in sep.signed_permutations(m)
            for q, t in sep.signed_permutations(k)}

def main():
    start = perf_counter()
    M, labels, ring = audit.matrix(8, 10)
    sep.require(M.shape == (2493, 2493), 'Wrong family or ambient dimension.')
    A = np.array(ring.basis, dtype=np.int64)
    covector_blocks = []
    for k, lam in ((2, (1, 1)), (3, (2, 2, 1))):
        g = canonical_separator(k, lam)
        sep.require(all(sum(exp) == 18 for exp in g), 'Wrong separator degree.')
        values, weights = sep.functional_table(g)
        columns = []
        for subset in combinations(range(8), k):
            order = tuple(j for j in range(8) if j not in subset) + subset
            # These are the orbit covectors, with harmless columnwise signs
            # omitted. The inverse permutation on a monomial permutes its
            # exponent tuple by order.
            columns.append(values[A[:, order] @ weights])
        K = np.array(columns, dtype=np.int64).T
        bound = int(np.max(np.abs(M))) * M.shape[1] * int(np.max(np.abs(K)))
        product = M @ K if bound < 2**63 else M.astype(object) @ K.astype(object)
        sep.require(not np.any(product), 'Exact annihilation failed.')
        print(f'k={k}: all {K.shape[1]} orbit covectors exactly annihilate the family.')
        covector_blocks.append(K)
        del values
    K = np.hstack(covector_blocks)
    lower_kernel = audit.rank(K)
    lower_family = audit.rank(M)
    sep.require(lower_kernel == 48 and lower_family == 2445, 'Unexpected modular ranks.')
    print('Modular lower bounds: rank(M) >= 2445, rank(K) >= 48.')
    print('Exact identity M K = 0 and 2445 + 48 = 2493 certify both ranks over Q.')
    print('The full annihilator is spanned by complete orbits, hence is stable.')
    print('CONCLUSION: W_{8,10} is S_8-stable, of dimension 2445 and codimension 48.')
    print(f'All checks passed in {perf_counter() - start:.2f} seconds.')

if __name__ == '__main__':
    main()
\end{python}
\end{fineprint}

\subsection{\texttt{procesi-n8-degree10-stability-results.txt}}

\begin{fineprint}
\begin{python}
k=2: all 28 orbit covectors exactly annihilate the family.
k=3: all 56 orbit covectors exactly annihilate the family.
Modular lower bounds: rank(M) >= 2445, rank(K) >= 48.
Exact identity M K = 0 and 2445 + 48 = 2493 certify both ranks over Q.
The full annihilator is spanned by complete orbits, hence is stable.
CONCLUSION: W_{8,10} is S_8-stable, of dimension 2445 and codimension 48.
All checks passed in 25.01 seconds.
\end{python}
\end{fineprint}

\subsection{\texttt{procesi-conjecture-19-1-verification.py}}

\begin{fineprint}
\begin{python}
#!/usr/bin/env python3
"""Independent audit of procesi-conjecture-19-1.tex.

Requirements: Python 3.10+, NumPy, SymPy.
Run:
    python procesi-conjecture-19-1-verification.py
    python procesi-conjecture-19-1-verification.py --all-degrees

The first command verifies the relation, exact degree-10 rank, all six
block repairs, both alternative full families, exact S_7-stability,
the identity action of the transposition class sum on the quotient,
and exact dimensions of the two raw polynomial orbits. The second
also verifies all degreewise rank claims for 1 <= n <= 7.

All polynomials and normal forms are computed over the integers.
Modular full-rank minors give characteristic-zero lower bounds.
Upper bounds and stability are checked by exact integer identities.
In particular, small modular rank is NEVER used as an upper bound.
Rational reconstruction is only a candidate generator: the resulting
annihilator is checked against the original integer matrix.

Conventions: rows are written from top to bottom; permutations send
x_i to x_{sigma(i)}; lexicographic order has x_1 > ... > x_n.
The reduction basis is h_i(x_i,...,x_n), with leading term x_i^i.

Do not run Python with -O: this audit deliberately uses assertions.
The source manuscript is neither read nor modified by this script.
"""
from functools import lru_cache
from itertools import product, permutations
from collections import defaultdict, Counter
from fractions import Fraction
from math import gcd, isqrt, lcm
import argparse
import gc
import time

try:
    import numpy as np
    import sympy as sp
except ImportError as exc:
    raise SystemExit("Install NumPy and SymPy before running this audit.") from exc

@lru_cache(None)
def tableaux(shape):
    if not shape: return ((),)
    n=sum(shape); result=[]
    for r, length in enumerate(shape):
        if r+1<len(shape) and length==shape[r+1]: continue
        smaller=list(shape); smaller[r]-=1
        if smaller[-1]==0: smaller.pop()
        for t in tableaux(tuple(smaller)):
            rows=list(t)
            if r==len(rows): rows.append((n,))
            else: rows[r]=rows[r]+(n,)
            result.append(tuple(rows))
    return tuple(result)

def partitions(n,m=None):
    if n==0:
        yield (); return
    if m is None: m=n
    for i in range(min(m,n),1-1,-1):
        for t in partitions(n-i,i): yield (i,)+t

@lru_cache(None)
def cocharge(t):
    n=sum(map(len,t)); row=[0]*(n+1)
    for r,rr in enumerate(t):
        for x in rr: row[x]=r
    cc=[0]*(n+1)
    for x in range(2,n+1): cc[x]=cc[x-1]+(row[x]>row[x-1])
    return tuple(tuple(cc[x] for x in rr) for rr in t)

def deg(t): return sum(map(sum,cocharge(t)))
def text(t): return '|'.join(''.join(map(str,r)) for r in t)
def parse(s): return tuple(tuple(map(int,r)) for r in s.split('|'))

@lru_cache(None)
def comps(d,n):
    if n==0: return ((),) if d==0 else ()
    if n==1: return ((d,),)
    return tuple((i,)+c for i in range(d+1) for c in comps(d-i,n-1))

class Ring:
    def __init__(self,n,d):
        self.n=n; self.d=d
        self.basis=tuple(a for a in product(*(range(i+1) for i in range(n))) if sum(a)==d)
        self.index={a:i for i,a in enumerate(self.basis)}
        self.tail={i:tuple((0,)*i+c for c in comps(i+1,n-i) if c[0]<i+1) for i in range(n)}
        self.nf=lru_cache(None)(self._nf)
    def _nf(self,a):
        # x_n^n=0; prune before any other reduction.
        if a[-1]>=self.n: return ()
        for i in range(self.n):
            if a[i]>i: break
        else: return ((self.index[a],1),)
        base=list(a); base[i]-=i+1
        out=defaultdict(int)
        for b in self.tail[i]:
            c=tuple(x+y for x,y in zip(base,b))
            for j,coef in self.nf(c): out[j]-=coef
        return tuple((j,c) for j,c in out.items() if c)
    def reduce(self,f):
        out=[0]*len(self.basis)
        for a,c in f.items():
            if c:
                for j,v in self.nf(a): out[j]+=c*v
        return out

@lru_cache(None)
def signed_perms(n):
    out=[]
    for p in permutations(range(n)):
        sign=(-1)**sum(p[i]>p[j] for i in range(n) for j in range(i+1,n))
        out.append((p,sign))
    return tuple(out)

def add(f,g,scale=1):
    out=defaultdict(int,f)
    for a,c in g.items(): out[a]+=scale*c
    return {a:c for a,c in out.items() if c}

def action(f,p):
    out={}
    for a,c in f.items():
        b=[0]*len(a)
        for i,j in enumerate(p): b[j]=a[i]
        out[tuple(b)]=c
    return out

def symmetrize(f,t,kind):
    n=sum(map(len,t))
    if kind=='col': blocks=[tuple(row[j]-1 for row in t if len(row)>j) for j in range(len(t[0]))]
    else: blocks=[tuple(x-1 for x in row) for row in t]
    for block in blocks:
        if len(block)==1: continue
        out=defaultdict(int)
        for a,c in f.items():
            for p,s in signed_perms(len(block)):
                b=list(a)
                for i,j in enumerate(p): b[block[j]]=a[block[i]]
                out[tuple(b)]+=c*(s if kind=='col' else 1)
        f={a:c for a,c in out.items() if c}
    return f

def poly(s,t,kind='col'):
    n=sum(map(len,s)); a=[0]*n
    for cr,tr in zip(cocharge(s),t):
        for c,x in zip(cr,tr): a[x-1]=c
    f={tuple(a):1}
    if kind=='both': return symmetrize(symmetrize(f,t,'row'),t,'col')
    return symmetrize(f,t,kind)

def matrix(n,d,kind='col',ring=None):
    if ring is None: ring=Ring(n,d)
    rows=[]; labels=[]
    for shape in partitions(n):
        ts=tableaux(shape)
        ss=[s for s in ts if deg(s)==d]
        for s in ss:
            for t in ts:
                rows.append(ring.reduce(poly(s,t,kind)))
                labels.append((s,t))
    return np.array(rows,dtype=np.int64),labels,ring

def rref(a,p=1000003,full=False):
    a=np.array(a,dtype=np.int64)
    for col in range(a.shape[1]):
        candidates=np.flatnonzero(a[r:,col])
        if len(candidates)==0: continue
        j=r+int(candidates[0])
        if j!=r: a[[r,j]]=a[[j,r]]
        a[r]=(a[r]*pow(int(a[r,col]),-1,p))
        if full:
            ii=np.flatnonzero(a[:,col]); ii=ii[ii!=r]
        else:
            ii=np.flatnonzero(a[r+1:,col])+r+1
        # Individual modular operations stay below p^2 (int64 safe).
        if len(ii): a[ii,col:]=(a[ii,col:]-a[ii,col,None]*a[r,None,col:])
        piv.append(col); r+=1
        if r==a.shape[0]: break
    return a[:r],piv

def rank(a,p=1000003): return len(rref(a,p)[1])

TERMS=[(5,'134|26|5|7'),(3,'127|34|5|6'),(9,'124|37|5|6'),(-2,'126|35|4|7'),(-4,'134|256|7'),(16,'126|357|4'),(24,'124|357|6'),(-12,'134|26|57'),(-24,'124|35|67'),(-8,'126|35|47')]

def relation():
    aset=[t for t in tableaux((3,2,1)) if t[0][1]==3 or t[1][0]==3]
    h={}; terms=[]
    for c,st in TERMS:
        s=parse(st); shape=tuple(map(len,s))
        for u in aset:
            t=[list(r) for r in u]
            for i,l in enumerate(shape):
                if i==len(t): t.append([7])
                elif len(t[i])<l: t[i].append(7)
            t=tuple(map(tuple,t)); assert t in tableaux(shape)
            terms.append((c,s,t)); h=add(h,poly(s,t),c)
    return h,terms,aset

def trans(f,i,j):
    n=len(next(iter(f)))
    p=list(range(n)); p[i],p[j]=p[j],p[i]
    return action(f,p)

def zact(f):
    n=len(next(iter(f))); out={}
    for i in range(n):
        for j in range(i+1,n): out=add(out,trans(f,i,j))
    return out

def reconstruct(x,p):
    x=int(x)
    if x==0: return Fraction(0)
    bound=isqrt(p//2)
    a,b=p,x; u,v=0,1
    while abs(b)>bound:
        q=a//b; a,b=b,a-q*b; u,v=v,u-q*v
    if abs(v)>bound or not v or gcd(b,v)!=1: raise ValueError((x,p,b,v))
    z=Fraction(b,v)
    if (z.numerator-x*z.denominator)
    return z

def orbit_certificate(f):
    n=len(next(iter(f))); allmon=comps(sum(next(iter(f))),n); idx={a:i for i,a in enumerate(allmon)}
    p=1000003
    vectors=[]; original=[]; echelon=[]; piv=[]
    def consider(g):
        v=np.zeros(len(allmon),dtype=np.int64)
        for a,c in g.items(): v[idx[a]]=c
        w=v
        for row,col in zip(echelon,piv):
            if w[col]: w=(w-w[col]*row)
        support=np.flatnonzero(w)
        if not len(support): return
        col=int(support[0]); w=(w*pow(int(w[col]),-1,p))
        vectors.append(v); original.append(g); echelon.append(w); piv.append(col)
    consider(f)
    i=0
    while i<len(original):
        for j in range(n-1): consider(trans(original[i],j,j+1))
        i+=1
        if len(original)>60: raise RuntimeError('unexpected large orbit')
    B=np.array(vectors,dtype=np.int64)
    print('modular orbit dimension',len(original),'coordinate pivots',piv,flush=True)
    inv=sp.Matrix(B[:,piv].tolist()).inv(method='DM')
    den=sp.ilcm(*[v.q for v in inv]); invnum=np.array([[int(v) for v in row] for row in (inv*den).tolist()],dtype=object)
    BB=B.astype(object)
    for g in original:
        for j in range(n-1):
            gg=trans(g,j,j+1); v=np.zeros(len(allmon),dtype=object)
            for a,c in gg.items(): v[idx[a]]=c
            coeff=v[piv]@invnum
            assert not np.any(coeff@BB-int(den)*v)
    print('exact orbit dimension',len(original),'inverse denominator',den,flush=True)
    return B,piv

def exact_annihilator(M, p=1000003):
    """Return an independent integer basis of the rational right kernel."""
    B, piv = rref(M, p, full=True)
    free = [i for i in range(M.shape[1]) if i not in piv]
    K = np.zeros((M.shape[1], len(free)), dtype=object)
    for j, col in enumerate(free):
        vals = [reconstruct(-B[i, col], p) for i in range(len(piv))]
        den = lcm(*(v.denominator for v in vals))
        K[col, j] = den
        for i, row in enumerate(piv):
            K[row, j] = int(vals[i] * den)
    # Reconstruction alone is not evidence: verify the exact identity.
    assert not np.any(M.astype(object) @ K), "Exact annihilator check failed"
    # The free-coordinate submatrix is diagonal and nonsingular.
    assert all(K[col, j] > 0 for j, col in enumerate(free))
    return K, free, len(piv)

def audit_degree10():
    start = time.time()
    R = Ring(7, 10)
    h, terms, aset = relation()
    assert len(aset) == 12 and len(terms) == 120
    assert len(set((s, t) for c, s, t in terms)) == 120
    assert all(deg(s) == 10 for c, s, t in terms)
    assert h and not any(R.reduce(h))
    print("Explicit relation: 120 distinct indexed summands; exact normal form zero.")
    zh = zact(h)
    assert zact(zh) == h
    hp, hm = add(h, zh), add(h, zh, -1)
    assert hp and hm
    print("Raw H: 1359 monomials; Z^2 H = H and both H+ and H- are nonzero.")

    M, labels, _ = matrix(7, 10, ring=R)
    assert M.shape == (573, 573)
    K, free, r = exact_annihilator(M)
    assert r == 552 and len(free) == 21
    print("Exact rank over Q: 552 (modular minor plus 21 exact annihilators).")
    # Also independently construct the stated 21 relations among the family.
    L, _, _ = exact_annihilator(M.T, p=1000000007)
    assert L.shape == (573, 21)
    print("Constructed and exactly verified 21 independent integer relations.")

    diagonal = [int(K[col, j]) for j, col in enumerate(free)]
    quotient_actions = []
    for i in range(6):
        acted = []
        for a in R.basis:
            b = list(a)
            b[i], b[i + 1] = b[i + 1], b[i]
            acted.append(R.reduce({tuple(b): 1}))
        # object arrays hold Python integers: no fixed-width overflow.
        A = np.array(acted, dtype=object)
        AK = A @ K
        assert not np.any(M.astype(object) @ AK), "W is not invariant"
        D = sp.Matrix([
            [sp.Rational(int(AK[col, k]), diagonal[k])
             for k in range(len(free))]
            for col in free
        ])
        assert sp.trace(D) == 1
        quotient_actions.append(D)
    print("All six adjacent transpositions preserve W, checked exactly.")
    print("Their quotient traces are all exactly 1.")
    Z = sp.zeros(21)
    for i in range(6):
        transposition = quotient_actions[i]
        for j in range(i + 1, 7):
            if j > i + 1:
                transposition = (quotient_actions[j - 1] * transposition
                                 * quotient_actions[j - 1])
            Z += transposition
    assert Z == sp.eye(21)
    content_one = [sh for sh in partitions(7)
                   if sum(c - r for r, length in enumerate(sh)
                          for c in range(length)) == 1]
    assert content_one == [(3, 3, 1)]
    assert len(tableaux((3, 3, 1))) == 21
    print("Z acts exactly as the identity on the quotient; its type is (3,3,1).")

    s1, s2, s3 = [parse(x) for x in
                  ('126|357|4', '124|357|6', '134|256|7')]
    assert set(t for t in tableaux((3, 3, 1)) if deg(t) == 10) == {s1, s2, s3}
    replacement = {
        kind: np.array([R.reduce(poly(s2, t, kind))
                        for t in tableaux((3, 3, 1))], dtype=np.int64)
        for kind in ('row', 'both')
    }
    for s in (s1, s2, s3):
        reduced = M[[ss != s for ss, t in labels]]
        assert reduced.shape == (552, 573)
        assert rank(reduced) == 552
        for kind in ('row', 'both'):
            assert rank(np.vstack([reduced, replacement[kind]])) == 573
        print(f"Remove block {text(s)}: rank 552; either stated repair has rank 573.")
    for kind in ('row', 'both'):
        N, _, _ = matrix(7, 10, kind, R)
        assert rank(N) == 573
        print(f"Full {kind} family has rank 573.")

    print("Exact raw orbit check for H+:")
    B, _ = orbit_certificate(hp)
    assert B.shape[0] == 21
    print("Exact raw orbit check for H-:")
    B, _ = orbit_certificate(hm)
    assert B.shape[0] == 21
    R.nf.cache_clear()
    print(f"Degree-10 audit passed in {time.time() - start:.1f} seconds.", flush=True)

def audit_all_degrees():
    start = time.time()
    for n in range(1, 8):
        records = []
        for d in range(n * (n - 1) // 2 + 1):
            R = Ring(n, d)
            M, labels, _ = matrix(n, d, ring=R)
            size, r = len(labels), rank(M)
            assert size == len(R.basis)
            assert r == size - (21 if (n, d) == (7, 10) else 0), (n, d, size, r)
            records.append(f"{d}:{r}/{size}")
            if n == 7:
                print(f"  n=7 degree={d}, rank={r}, dimension={size}", flush=True)
            R.nf.cache_clear()
            del M, labels, R
            gc.collect()
        print(f"n={n}, degree:rank/dimension: " + ", ".join(records), flush=True)
    print(f"All degreewise claims passed in {time.time() - start:.1f} seconds.")

def main():
    parser = argparse.ArgumentParser(description=__doc__)
    parser.add_argument('--all-degrees', action='store_true',
                        help='also test every degree for 1 <= n <= 7')
    args = parser.parse_args()
    if not __debug__:
        raise SystemExit('Run without -O so that verification assertions execute.')
    audit_degree10()
    if args.all_degrees:
        audit_all_degrees()
    print('ALL REQUESTED CHECKS PASSED.')

if __name__ == '__main__':
    main()
\end{python}
\end{fineprint}

\subsection{\texttt{procesi-conjecture-19-1-verification-results.txt}}

\begin{fineprint}
\begin{python}
Explicit relation: 120 distinct indexed summands; exact normal form zero.
Raw H: 1359 monomials; Z^2 H = H and both H+ and H- are nonzero.
Exact rank over Q: 552 (modular minor plus 21 exact annihilators).
Constructed and exactly verified 21 independent integer relations.
All six adjacent transpositions preserve W, checked exactly.
Their quotient traces are all exactly 1.
Z acts exactly as the identity on the quotient; its type is (3,3,1).
Remove block 126|357|4: rank 552; either stated repair has rank 573.
Remove block 124|357|6: rank 552; either stated repair has rank 573.
Remove block 134|256|7: rank 552; either stated repair has rank 573.
Full row family has rank 573.
Full both family has rank 573.
Exact raw orbit check for H+:
modular orbit dimension 21 coordinate pivots [361, 1076, 397, 367, 1083, 1082, 368, 403, 404, 408, 568, 1112, 1118, 1241, 409, 569, 596, 1247, 1397, 1311, 1403]
exact orbit dimension 21 inverse denominator 8640
Exact raw orbit check for H-:
modular orbit dimension 21 coordinate pivots [368, 1083, 397, 367, 1076, 1082, 361, 408, 1112, 1241, 1247, 1311, 1397, 3078, 1123, 1408, 3243, 1431, 3084, 3249, 3313]
exact orbit dimension 21 inverse denominator 720
Degree-10 audit passed in 6.3 seconds.
n=1, degree:rank/dimension: 0:1/1
n=2, degree:rank/dimension: 0:1/1, 1:1/1
n=3, degree:rank/dimension: 0:1/1, 1:2/2, 2:2/2, 3:1/1
n=4, degree:rank/dimension: 0:1/1, 1:3/3, 2:5/5, 3:6/6, 4:5/5, 5:3/3, 6:1/1
n=5, degree:rank/dimension: 0:1/1, 1:4/4, 2:9/9, 3:15/15, 4:20/20, 5:22/22, 6:20/20, 7:15/15, 8:9/9, 9:4/4, 10:1/1
n=6, degree:rank/dimension: 0:1/1, 1:5/5, 2:14/14, 3:29/29, 4:49/49, 5:71/71, 6:90/90, 7:101/101, 8:101/101, 9:90/90, 10:71/71, 11:49/49, 12:29/29, 13:14/14, 14:5/5, 15:1/1
  n=7 degree=0, rank=1, dimension=1
  n=7 degree=1, rank=6, dimension=6
  n=7 degree=2, rank=20, dimension=20
  n=7 degree=3, rank=49, dimension=49
  n=7 degree=4, rank=98, dimension=98
  n=7 degree=5, rank=169, dimension=169
  n=7 degree=6, rank=259, dimension=259
  n=7 degree=7, rank=359, dimension=359
  n=7 degree=8, rank=455, dimension=455
  n=7 degree=9, rank=531, dimension=531
  n=7 degree=10, rank=552, dimension=573
  n=7 degree=11, rank=573, dimension=573
  n=7 degree=12, rank=531, dimension=531
  n=7 degree=13, rank=455, dimension=455
  n=7 degree=14, rank=359, dimension=359
  n=7 degree=15, rank=259, dimension=259
  n=7 degree=16, rank=169, dimension=169
  n=7 degree=17, rank=98, dimension=98
  n=7 degree=18, rank=49, dimension=49
  n=7 degree=19, rank=20, dimension=20
  n=7 degree=20, rank=6, dimension=6
  n=7 degree=21, rank=1, dimension=1
n=7, degree:rank/dimension: 0:1/1, 1:6/6, 2:20/20, 3:49/49, 4:98/98, 5:169/169, 6:259/259, 7:359/359, 8:455/455, 9:531/531, 10:552/573, 11:573/573, 12:531/531, 13:455/455, 14:359/359, 15:259/259, 16:169/169, 17:98/98, 18:49/49, 19:20/20, 20:6/6, 21:1/1
All degreewise claims passed in 14.8 seconds.
ALL REQUESTED CHECKS PASSED.
\end{python}
\end{fineprint}

\subsection{\texttt{sagemath-verification.py}}
\label{subsec.dg-verify}

This is my (DG)'s independent verification of the claims
in this note.

\begin{fineprint}
\begin{python}
n = 8
N = (n*(n-1))//2
d = 15
Pn = PolynomialRing(QQ, "x", n)
xs = Pn.gens()

def Alt_coefficient(h):
    # This is Alt(h) / Delta, assuming that h is a polynomial
    # of degree \leq N in Pn.
    res = 0
    for c, m in h:
        mex = m.exponents()[0]
        if len(set(mex)) != len(mex):
            continue
        per = Permutation([exp+1 for exp in mex])
        res += c * per.sign()
    return res

def cocharge_tableau(T):
    # Cocharge tableau of a standard tableau T.
    # Encoded as a tuple of tuples to save time.
    n = sum(len(row) for row in T)
    dess = T.standard_descents()
    cocharges = [sum(1 for i in dess if i < k)
                 for k in range(1, n+1)]
    return tuple(tuple(cocharges[ent-1] for ent in row)
                 for row in T)

S = StandardTableau([[1,3,4,7],[2,5,8],[6]])
T = StandardTableau([[1,2,4,5],[3,6,7],[8]])
T45 = Tableau([[1,2,5,4],[3,6,7],[8]])

def FTS(T, ccS):
    # the polynomial F_T^S,
    # taking the cocharge tableau ccS of S as input instead of S
    ColT = T.column_stabilizer()
    res = Pn.zero()
    for w in ColT:
        res += w.sign() * Pn.prod(xs[w(Tent)-1]**(ccSent)
                                  for (Trow, ccSrow) in zip(T, ccS)
                                  for (Tent, ccSent) in zip(Trow, ccSrow))
    return res

def DIa(I, a):
    # D_I(a), where I is a subset (as tuple) and a is a tuple.
    I = sorted(I)
    M = Matrix(Pn, [[xs[i_r-1]**a_s for i_r in I]
                    for a_s in a])
    return M.det()

q = DIa((2,7,8), (0,1,2)) * (103 * DIa((3,4), (0,7)) + 48 * DIa((3,4), (1,6))) \
    - 32 * DIa((2,7,8), (0,2,3)) * DIa((3,4), (2,3)) \
    + 105 * DIa((2,7,8), (1,2,3)) * DIa((3,4), (1,3)) \
    + (-32 * DIa((2,7,8), (0,1,6)) + 77*DIa((2,7,8), (1,2,4))) * DIa((3,4), (1,2)) \
    - 60 * DIa((2,7,8), (0,1,7)) * DIa((3,4), (0,2)) \
    + 77 * DIa((2,7,8), (0,2,7)) * DIa((3,4), (0,1))

g = DIa((1,5,6), (0,1,2)) * q

def Lg(h):
    return Alt_coefficient(g*h)

assert(Lg(FTS(T45, cocharge_tableau(S))) == -1440) # non-vanishing
for lam in Partitions(8):
    for S2 in StandardTableaux(lam):
        ccS2 = cocharge_tableau(S2)
        if sum(ent for row in ccS2 for ent in row) != 15:
            continue # wrong degree
        for T2 in StandardTableaux(lam):
            assert(Lg(FTS(T2, ccS2)) == 0)
    print("done with " + str(lam))
print("done")
\end{python}
\end{fineprint}

\end{document}